\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{185C79}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Repeated arc tests on a circle},pdfauthor={Jaden Wong},pdfsubject={Optimal separation, rotation classes and placement costs}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Extremal combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Repeated arc tests on a circle\par}
\vspace{.55em}
\noindent{\Large Optimal separation, rotation classes and placement costs\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05D99}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A target occupies one of $n$ cyclically ordered positions. Each binary test covers $k$ consecutive positions, and distinct copies of a test can fail separately. For $2\le k\le n/2$ and required Hamming distance $d\ge2$ we determine the minimum number of tests, classify all minimizing multiplicity vectors and count them up to rotation. The local lower bound from adjacent positions is sharp. In one divisibility regime it admits spurious minimizers, and we give an exact subtraction for those vectors. A weighted version counts optimal placements by cost. We also obtain a linear scan for checking separation and an exact cost rule in the exceptional regime.
\end{abstract}

\section{A target and a bank of tests}

A circular track has $n$ numbered stops. Exactly one stop is occupied. A test asks whether the occupied stop is among $k$ consecutive stops, starting at a specified location. All questions must be chosen before any answers are available. Several devices can cover the same arc. Every device returns its own bit.

Consider twelve stops, tests of length three and a requirement that every pair of possible target positions differ in at least three reported bits. Two neighboring positions differ only on tests ending at the first one or starting at the second. Counting such changes around the circle gives a lower bound of eighteen tests. Many placements attain equality on every neighboring pair. For example, take three copies at each of the starts
\[
 3,4,5,9,10,11
\]
and none elsewhere, numbering from zero. The targets at 2 and 8 both give all-zero answers. Thus exact balance on neighbors can coexist with complete failure to distinguish distant points.

We will see that precisely 40 of the 64 placements attaining the neighboring bound in this example are valid, and that they form eight rotation classes. The same calculation works without enumerating the answer vectors, including for large multiplicities. Its main step is to recognize that a potential obstruction can be localized to a unique short interval in a period of the placement.

\lead{Model.}
Write positions in $\mathbb Z/n\mathbb Z$. Let $x_i$ be the nonnegative integer number of tests starting at $i$, covering $i,\ldots,i+k-1$. A placement is the vector $x$, so permutations of devices with the same start are immaterial. Write $M=\sum_i x_i$. The answer column of position $v$ lists the $M$ true answers there, in a fixed order of the devices. Write $D_x(u,v)$ for the Hamming distance of two such columns. A placement is valid when $D_x(u,v)\ge d$ for every $u\ne v$.

Our assumptions throughout are
\[
 n\ge4,\qquad 2\le k\le n/2,\qquad d\ge2.
\]
Complementing every test exchanges length $k$ with length $n-k$ up to a change of starts and preserves all distances. The restriction to the shorter length is therefore convenient. We count the empty answer column as a legitimate possibility because the target is guaranteed to be present.

If up to $e$ bits can be wrong and a further $f$ answers can be erased at known locations, distance $2e+f+1$ suffices for unique recovery. Indeed two candidate columns could differ at most on the erased positions and the two error sets. Conversely a pair at distance at most $2e+f$ can be made ambiguous by erasing up to $f$ of the disagreements and splitting the rest into two sets of size at most $e$. This interpretation requires separate failure coordinates even for repeated copies. A common outage of all copies at a start is a different model.

\lead{Context.}
For odd $k$ the arcs are radius-$(k-1)/2$ neighborhoods in a cycle after reindexing. Identifying codes on paths and cycles are studied by Chen, Lu and Miao \cite{chen}. Their setting includes a coverage condition. Jean and Seo \cite{jean} discuss several fault models for identifying codes. Our placement allows integer repetitions, includes even lengths and asks for a prescribed distance only between actual target positions. These choices matter for the count. The analysis below includes the orbit count under rotations and a secondary optimization over placement costs.

\section{Main result}

Put $g=\gcd(n,k)$ and $m=n/g$. The step $i\mapsto i+k$ partitions the starts into $g$ orbits of size $m$. Let $L$ be the smallest number of tests and let $A$ count the distinct placements with $L$ tests that are valid, keeping the positions labelled. Define
\[
 b=\left\lfloor\frac{d-1}{2}\right\rfloor .
\]

\begin{thm}\label{main}
The minimum and the number attaining it are
\[
 L=g\left\lceil\frac{md}{2}\right\rceil
\]
and
\[
 A=\begin{cases}
 1 & m\text{ odd},\ d\text{ even},\\
 m^g & m\text{ odd},\ d\text{ odd},\\
 (d+1)^g-2g\binom{g+b}{g}
       &m\text{ even},\ m>2,\ k=g,\\
 (d+1)^g &\text{otherwise}.
 \end{cases}
\]
Every minimizer has the orbit structure in Lemma~\ref{local}. In the subtraction case one must additionally exclude the light windows described in Section~\ref{light}.
\end{thm}

For even $d$ the minimum always equals $nd/2$. For odd $d$ the additional cost above $nd/2$ is $g/2$ if the step orbits are odd, and zero otherwise. The correction to the number of placements has a different origin. It occurs on even orbits and does not change the minimum.

\section{Testing a placement}

Define the weight of the window beginning at $i$ by
\[
 W_i=x_i+\cdots+x_{i+k-1}.
\]
It counts affirmative tests for the target $i+k-1$. Using the beginning of the answer window as the index removes an irrelevant shift from the formulas.

\begin{lem}\label{scan}
A placement is valid exactly when both of the following hold.
\begin{enumerate}
\item $x_i+x_{i+k}\ge d$ at every start.
\item $W_i+W_{i+t}\ge d$ for all starts and all $k\le t\le n-k$.
\end{enumerate}
\end{lem}
\begin{proof}
For $1\le t\le k$ the symmetric difference of the windows at $i$ and $i+t$ consists of the first $t$ starts in the first window and the last $t$ starts in the second. The distance is
\begin{equation}\label{near}
 \sum_{j=0}^{t-1}(x_{i+j}+x_{i+k+j}).
\end{equation}
This holds also at $t=k$ and when $2k=n$. At $t=1$ the first condition is necessary. It implies a lower bound of $td$ throughout this range. Reverse the order of the positions for $n-k\le t<n$. In the remaining range the windows are disjoint, giving the second condition exactly.
\end{proof}

This yields an $O(n)$ arithmetic test even for a placement having more than the minimum number of devices. Compute the $W_i$ by updating one departing and one incoming start. Extend the window sequence periodically to length $2n$. For increasing $i$ find the minimum of $W_j$ over $i+k\le j\le i+n-k$. Maintain a deque of eligible indices with increasing values. Before appending an index discard trailing entries with value at least its value. Such entries expire earlier and will never offer a smaller minimum. Discard expired indices at the front. Each index enters once and leaves at most once, proving the bound. Comparing each minimum plus $W_i$ with $d$ completes the test.

The same scan can return a pair witnessing failure. If the local check fails, two consecutive columns already witness it. Otherwise retain the front index at any failed minimum test. The corresponding windows specify the two target positions after adding $k-1$.

\section{Forcing equality on the step orbits}

Order one orbit by repeatedly adding $k$ and write $u_0,\ldots,u_{m-1}$ for its multiplicities, with subscripts cyclic. Each local constraint is $u_i+u_{i+1}\ge d$. Its slack is the nonnegative integer $s_i=u_i+u_{i+1}-d$. Hence
\[
 2\sum_i u_i=md+\sum_i s_i .
\]
This gives the claimed lower bound separately on every orbit. To attain the global bound, each orbit must attain its own bound.

\begin{lem}\label{local}
The complete list attaining the local bound on one orbit is as follows.
\begin{enumerate}
\item For even $m$ the entries alternate between $a$ and $d-a$, with $0\le a\le d$.
\item For odd $m$ and even $d$ all entries equal $d/2$.
\item For odd $m$ and odd $d=2a+1$, one edge joins two entries $a+1$, and all other edges alternate between $a$ and $a+1$. There are exactly $m$ choices.
\end{enumerate}
\end{lem}
\begin{proof}
If $md$ is even all slacks must vanish. Two consecutive tight equations imply $u_{i+2}=u_i$. An even orbit allows any first value between zero and $d$, and an odd orbit forces the two values to coincide. This proves the first two parts.

If $md$ is odd, exactly one slack equals one. Deleting its edge leaves a path of even length. Along this path the tight equations force equal endpoint values. Their sum on the deleted edge is $d+1$, hence both equal $a+1$. Every internal value is now forced. Conversely placing the slack at any one of the $m$ edges gives the described solution.
\end{proof}

For odd $m$ every entry is at least $\lfloor d/2\rfloor$. A window has at least $2\lfloor d/2\rfloor$ devices because $k\ge2$. Two disjoint windows therefore separate their targets by at least $4\lfloor d/2\rfloor\ge d$ when $d\ge2$. This proves both odd cases of Theorem~\ref{main}. The argument explains the lower bound on $d$. For $d=1$ a pair of uncovered positions can require a separate analysis on odd orbits.

\section{Even orbits and ordinary periods}\label{light}

Suppose now that $m$ is even. Put $l=k/g$. Since $\gcd(l,m)=1$, the integer $l$ is odd. On an optimal local placement, advancing by $k$ complements a value about $d$, and advancing by $2k$ preserves it. As $\gcd(2k,n)=2g$, invariance under $2k$ gives invariance under $2g$. Advancing by $k$ consequently acts like advancing by $g$. Thus every such placement is the repetition of
\begin{equation}\label{period}
 y_0,\ldots,y_{g-1},d-y_0,\ldots,d-y_{g-1},
 \qquad 0\le y_i\le d.
\end{equation}
Conversely any choice of these integers satisfies every local equation with equality. This representation uses ordinary order along the circle, rather than step order. In particular every $2g$ consecutive entries sum to $gd$.

If $l\ge3$, every window of length $k$ contains at least one full period. Its weight is at least $gd$, which proves the far condition. If $m=2$, the assumptions give $n=2k$ and the only disjoint window is the opposite one. Their combined weight is $kd$, again sufficient. Thus the remaining question is exactly the case $k=g$ and even $m\ge4$.

\begin{lem}\label{bad}
In the remaining case a local optimum is valid if and only if $W_i\ge\lceil d/2\rceil$ for all $i$. Among the $2g$ starting phases there can be at most one with $W_i\le b$.
\end{lem}
\begin{proof}
The window at $i+2g$ is disjoint from the window at $i$ and has identical weight, since $n\ge4g$. This proves necessity. The far condition in Lemma~\ref{scan} proves sufficiency.

For distinct phases choose the shorter cyclic displacement $t$ on the $2g$-period, so $1\le t\le g$. The symmetric difference has weight $td$ by \eqref{near}. The sum of the window weights is at least their symmetric difference. It cannot be at most $2b<d$.
\end{proof}

For any prescribed phase the entries in its $g$ consecutive positions are free coordinates in $\{0,\ldots,d\}^g$. Their complements supply the remaining positions. The number of choices summing to at most $b$ equals $\binom{g+b}g$, since $b<d$ makes the upper coordinate bounds redundant. This is the count of weak compositions of $b$ into $g+1$ parts, using the last part for unused mass. By Lemma~\ref{bad} the excluded sets for distinct phases are disjoint. Subtracting them gives the exceptional term of Theorem~\ref{main}.

It remains to check existence in that case. Taking all $y_i=\lfloor d/2\rfloor$ gives each window at least $g\lfloor d/2\rfloor\ge\lceil d/2\rceil$ because $g=k\ge2$ and $d\ge2$. This finishes the proof of Theorem~\ref{main}.

\section{Rotations and periodic designs}

Some applications distinguish a marked origin on the circle. Others treat a simultaneous rotation of all tests as irrelevant. Reflections are kept distinct here. Let $F_j$ count valid optimal placements fixed by a rotation through $j$ starts. The number of rotation classes is
\[
 \frac1n\sum_{j=0}^{n-1}F_j .
\]
Indeed each orbit of placements contributes its size times the size of one stabilizer, which is $n$.

\begin{thm}\label{rotate}
For odd $m$ and even $d$ we have $F_j=1$. For odd $m$ and odd $d$, put $z=\gcd(j,g)$. Then
\[
 F_j=\begin{cases}m^z&m\mid j/z,\\0&\text{otherwise}.\end{cases}
\]
For even $m$, let $L_j=\gcd(j,2g)$. If $L_j\mid g$, the answer is one for even $d$ and zero for odd $d$. Otherwise
\[
 F_j=(d+1)^{L_j/2}
 -\mathbf 1_{\{L_j=2g,\ k=g,\ m>2\}}\,2g\binom{g+b}{g}.
\]
\end{thm}
\begin{proof}
In the nonconstant odd case a choice of one slack edge per step orbit determines everything. Rotation permutes the $g$ residue classes modulo $g$ in $z$ cycles of length $g/z$. Choose the slack edge on one orbit per cycle and transport it by rotation. The choice is consistent on returning exactly when translation by $jg/z$ fixes the distinguished edge. Its start must return to the same position, since a step orbit of odd size at least three has distinct oriented edges. Thus $n\mid jg/z$, as required. There are $m$ choices independently for each cycle.

In the even case a fixed vector has period $L_j$. If this divides $g$, complementation forces every value to equal $d/2$. Such a vector is valid whenever integral. Otherwise $L_j=2a$ with $a\mid g$ and $g/a$ odd. This follows by comparing the powers of two in $L_j$ and $g$, since $L_j\mid2g$. The translation by $g$ then shifts by $a$ modulo $2a$, so the vector is freely specified by $a$ entries and their complements.

A light window only needs to be excluded in the exceptional case. If the period $L_j$ is strictly less than $2g$, a light phase would repeat at two distinct phases of the $2g$-period. Lemma~\ref{bad} forbids that. At full period we subtract the original excluded count.
\end{proof}

\lead{Example.}
For $n=12,k=3,d=3$, the labelled count is $4^3-6\binom43=40$. Rotations by zero and six each fix all 40 vectors. The four rotations with greatest common divisor two with six fix four vectors each. All other rotations fix none. The quotient count is $(80+16)/12=8$. Merely dividing the labelled count by the number of stops would give a noninteger answer.

\section{Costs among minimum-size placements}

Give a copy starting at $i$ an integer price $c_i\ge0$. We first insist on the smallest possible number of devices, then minimize price among those placements. A solution minimizing price with no restriction on device count could be different.

For odd $m$ the choices on the step orbits are independent. If the price of an allowed local pattern $u$ on orbit $J$ is $C_J(u)$, the generating polynomial of total prices is
\[
 \prod_J\left(\sum_{u} z^{C_J(u)}\right).
\]
The inner sum has either one or $m$ terms by Lemma~\ref{local}. The least exponent with nonzero coefficient gives the minimum price and its coefficient counts the ties.

For even $m$, collect the prices of positions congruent to $i$ modulo $2g$ into $p_i$. Formula \eqref{period} gives the unrestricted price polynomial
\begin{equation}\label{price}
 \prod_{i=0}^{g-1}\sum_{a=0}^d z^{p_i a+p_{i+g}(d-a)} .
\end{equation}
Outside the exceptional case this is already the answer. In that case subtract, for each phase $j=0,\ldots,2g-1$,
\[
 \sum_{v=0}^{b}[u^v]\prod_{i=0}^{g-1}
 \sum_{a=0}^{b} u^a z^{p_{j+i}a+p_{j+i+g}(d-a)}
\]
with indices read modulo $2g$. The auxiliary exponent records the weight in the phase window, and the same uniqueness argument as before prevents double subtraction. Computing this correction only requires polynomials truncated at degree $b$ in $u$.

\subsection*{A direct minimum-price rule}

There is a shorter method if only the least cost is wanted. Start at an unrestricted cheapest pattern from \eqref{price}, choosing either endpoint of the range in the event of a price tie. If this pattern is valid we are done. Otherwise its unique light phase is entirely zero, since all its entries are either zero or $d$. Reindex to start at that phase and write $a_i$ for the entries in its window, initially all zero. Define
\[
 w_i=p_i-p_{i+g}\ge0,\quad
 c=\lceil d/2\rceil,\quad b=c-1.
\]
The additional cost of changing the window is $\sum_i w_i a_i$. A neighboring phase starting one step later has weight $\sum a_i+d-2a_0$. The one starting one step earlier has weight $\sum a_i+d-2a_{g-1}$.

\begin{prop}\label{priceopt}
For even $d$ the least extra cost is $c\min_i w_i$. For odd $d$, let $w_{(1)}\le w_{(2)}$ be the two smallest costs at distinct positions. The least extra cost is
\[
 \min\left\{(c-1)w_{(1)}+w_{(2)},\
                  c\min_{0<i<g-1}w_i\right\},
\]
with an empty inner minimum interpreted as infinity.
\end{prop}
\begin{proof}
At least $c$ units are needed. For a window of total weight exactly $c$, any phase at cyclic distance $t\ge2$ has weight at least $td-c\ge c$ by the symmetric difference bound. For the two neighbors the inequalities reduce to $2a_0\le d$ and $2a_{g-1}\le d$. When $d$ is even, placing all $c$ units at a cheapest coordinate works. When $d$ is odd, only the two boundary coordinates are forbidden from receiving all $c$ units. The cheapest split uses $c-1$ units at a cheapest coordinate and one at a second cheapest. This is feasible because $c\ge2$. The alternative is to concentrate on a single interior coordinate.

To check that a higher total cannot improve the odd case, take any valid assignment. If it has two or more positive coordinates, retain $c$ units including at least one at each of two different positions. This never increases cost and gives a valid split. If it is supported at just one boundary coordinate, one neighbor has weight $d-\sum a_i<c$, impossible. If it is supported at an interior coordinate, retain just $c$ units there. This exhausts the possibilities.
\end{proof}

For the opening example, let the prices around the track be two copies of $(1,1,1,3,2,4)$. An unrestricted minimum uses three copies at the first three starts in each period, for total price 18. Rotate to the opposite empty half. The extra unit prices are $4,2,6$, and $c=2$. The interior concentration costs four extra, compared with six for a split. The unique cheapest valid placement therefore costs 22. Its period in the original coordinates is $(3,1,3,0,2,0)$.

\section{Finite comparisons and limits}

The following table reports $(L,A,R)$, where $R$ denotes the rotation count. It includes a half-circle, a nontrivial long window with even orbits, and cases where the local count needs the subtraction.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
&&\multicolumn{3}{c}{$d=2$}&\multicolumn{3}{c}{$d=3$}\\
$n$&$k$&$L$&$A$&$R$&$L$&$A$&$R$\\
\midrule
6&2&6&1&1&10&9&2\\
8&2&8&5&2&12&4&1\\
10&4&10&1&1&16&25&3\\
12&3&12&21&5&18&40&8\\
12&4&12&1&1&20&81&8\\
12&5&12&3&2&18&4&2\\
12&6&12&729&63&18&4096&344\\
15&6&15&1&1&24&125&9\\
18&6&18&1&1&30&729&42\\
20&5&20&233&25&30&964&98\\
24&9&24&27&6&36&64&12\\
\bottomrule
\end{tabular}
\end{center}

For fixed $g=k$ and even $m>2$, increasing the required distance has a simple effect on the proportion of invalid local optima. As $d\to\infty$ the fraction tends to
\[
 \frac{2g}{2^g g!}.
\]
Indeed $b/d\to1/2$ and the product formula for $\binom{g+b}g$ gives the limit upon division by $(d+1)^g$. For $g=2$ the limit is one half. For large $g$ it decreases rapidly. The proportion is independent of the number of repeated periods once there are at least two.

The local analysis relies on having a single test length. With several lengths the adjacent constraints still count the devices starting and ending at a boundary, but they no longer split into the same step orbits. A second limitation concerns a possible empty track. If absence must be distinguished from every target, each column must also have weight at least $d$. The exceptional-case threshold $\lceil d/2\rceil$ then no longer suffices.

\section{Verification}

The accompanying \texttt{anc/check.py} performs 37 searches over multiplicity vectors in ordinary position order. It covers $4\le n\le10$ for $d=2$, through nine for $d=3$ and through eight for $d=4$, with every admissible length. Capping each entry at $d$ is safe because any distance using that entry already receives $d$ from it alone. The search prunes violations of adjacent constraints and branches whose current cost in devices exceeds a known feasible total. It does not impose the asserted optimum or the parity classification. Distances are checked by constructing the actual binary answer columns. The searches find 1594 labelled optimum placements in total. Canonical rotations and the fixed counts for every shift are compared with the formulas.

A further 369 parameter choices test 27303 local patterns against direct distances. For the price example the program compares the full price histogram with a product calculation followed by explicit subtraction. The appendix files require only the Python standard library and Lean 4.19.0 respectively.

The file \texttt{anc/Proof.lean} proves the summation bound for two equal-total lists satisfying the paired inequalities, the two-step equality, the arithmetic at a distinguished odd edge and the window inequalities for uniqueness, repetition and separation. Two strict runs were performed. The reduction from geometry, the full classification, orbit enumeration and price argument are written proofs outside the formalization.

\lead{Provenance.}
OpenAI Codex generated the mathematics, exposition and verification files under the direction of contributor Jaden Wong. No human review is claimed.


\begin{thebibliography}{9}
\bibitem{chen}
C. Chen, C. Lu and Z. Miao.
\href{https://arxiv.org/abs/0908.2750}{Identifying codes and locating-dominating sets on paths and cycles}. arXiv:0908.2750.
\bibitem{jean}
D. C. Jean and S. J. Seo.
\href{https://arxiv.org/abs/2112.01685}{Fault-tolerant identifying codes in special classes of graphs}. arXiv:2112.01685.
\end{thebibliography}
\end{document}